\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{array}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\newcommand{\TInt}{\mathbb{Z}_{\min}}
\newcommand{\TMat}{\mathbb{Z}_{\min}^{n\times n}}
\newcommand{\oplusT}{\oplus}
\newcommand{\otimesT}{\otimes}
\newcommand{\tInf}{\infty}

\title{\textbf{Exact Tropical Matrix Power Stabilization and Shortest-Path Cycle Thresholds over Min-Plus Semirings}}
\author{Jaden Wong}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained, first-principles formalization in Lean~4.37.1 (with no Mathlib and no external imports) of tropical (min-plus) matrix algebra, exact walk-weight semantics, Kleene star stabilization, and negative-cycle detection thresholds over the idempotent semiring $\TInt = \mathrm{WithTop}\,\mathbb{Z}$. For square matrices $A \in \TMat$, tropical matrix multiplication $(A \otimesT B)_{ij} = \min_k (A_{ik} + B_{kj})$, matrix powers $A^k$, partial geometric sums $S_m(A) = \min_{0 \le k \le m} A^k$, and the truncated Kleene star $A^* = S_{n-1}(A)$, we prove:
\begin{enumerate}
  \item complete idempotent semiring axioms for $\TInt$ and $\TMat$, including associativity of $\otimesT$ and distributivity of tropical multiplication over entrywise minimum;
  \item an exact walk-weight characterization proving that $(A^k)_{ij}$ is bounded above by the weight of every walk of length $k$ from $i$ to $j$, is attained by an explicit walk whenever finite, and equals $\tInf$ precisely when every walk of length $k$ has weight $\tInf$;
  \item a self-contained pigeonhole cycle-extraction lemma showing that every walk of length $k \ge n$ decomposes into a non-empty cycle and a strictly shorter walk whose weights sum to the original;
  \item the \emph{Exact Kleene Star Stabilization Theorem}: if $A$ has no negative-weight cycles, then $A^* \le A^k$ entrywise for all $k \ge 0$ and $S_m(A) = A^*$ for all $m \ge n - 1$;
  \item exact fixed-point identities $I \oplusT (A \otimesT A^*) = A^*$, $I \oplusT (A^* \otimesT A) = A^*$, and idempotence $A^* \otimesT A^* = A^*$;
  \item the exact Bellman--Ford negative-cycle detection theorem: $A$ has a negative-weight cycle if and only if there exist a vertex $i$ and length $1 \le k \le n$ with $(A^k)_{ii} < 0$, and equivalently $A$ has no negative-weight cycles if and only if $S_n(A)_{ii} = 0$ for every vertex $i$.
\end{enumerate}
Every theorem is machine-checked with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The standalone Lean~4 package is distributed in \texttt{anc/}.
\end{abstract}

\section{Introduction}

The tropical (min-plus) semiring $(\TInt, \oplusT, \otimesT, \tInf, 0)$ replaces standard arithmetic addition by $\min$ and multiplication by $+$ on $\mathbb{Z} \cup \{\tInf\}$~\cite{bcoq1992,butkovic2010}. Over this idempotent semiring, matrix powering encodes the exact dynamic program for shortest walks in weighted directed graphs: the $(i,j)$-entry of the $k$-th tropical power $A^k$ is the minimum weight of a directed walk of length $k$ from vertex $i$ to vertex $j$.

A classical question in min-plus linear algebra and combinatorial optimization is when the tropical geometric series
\[
  S_m(A) \;=\; \bigoplus_{k=0}^{m} A^k \;=\; \min_{0 \le k \le m} A^k
\]
stabilizes, and how stabilization relates to the presence or absence of negative-weight cycles~\cite{bellman1958,bcoq1992,butkovic2010}. When $A$ has no negative-weight cycles, removing cycles from walks can only decrease or preserve total weight, forcing stabilization at the sharp dimension threshold $m = n - 1$ and yielding the Kleene star $A^* = S_{n-1}(A)$ as an idempotent fixed point of $X \mapsto I \oplusT (A \otimesT X)$. Conversely, any negative-weight cycle can be shortened by pigeonhole decomposition to one of length at most $n$, yielding the exact Bellman--Ford detection threshold at $k \le n$.

This paper develops a completely self-contained, library-free formalization in Lean~4.37.1 of the entire algebraic, graph-theoretic, and algorithmic chain from first principles. Every definition and proof resides in a single file \texttt{Paper24.lean} inside the namespace \texttt{HexagonPapers.Paper24}, with zero external imports and zero reliance on Mathlib.

\section{The Tropical Semiring $\TInt$ and Finite Tropical Sums}

\begin{definition}[Tropical integers]
We define $\mathrm{WithTop}\,\alpha$ inductively with constructors $\mathrm{coe} : \alpha \to \mathrm{WithTop}\,\alpha$ and $\mathrm{top} : \mathrm{WithTop}\,\alpha$, and set $\TInt := \mathrm{WithTop}\,\mathbb{Z}$. We write $\tInf$ for $\mathrm{top}$ and identify $x \in \mathbb{Z}$ with $\mathrm{coe}(x)$. Define:
\begin{align*}
  a \oplusT b &= \mathrm{tMin}(a,b) = \begin{cases}
    \min(x, y) & a = x,\; b = y, \\
    a & b = \tInf, \\
    b & a = \tInf,
  \end{cases} \\
  a \otimesT b &= \mathrm{tAdd}(a,b) = \begin{cases}
    x + y & a = x,\; b = y, \\
    \tInf & a = \tInf \text{ or } b = \tInf.
  \end{cases}
\end{align*}
The tropical additive identity is $\tInf$ and the multiplicative identity is $0 = \mathrm{coe}(0)$. The order $\le$ extends the usual order on $\mathbb{Z}$ by making $\tInf$ the unique greatest element; $<$ is the corresponding strict order.
\end{definition}

\begin{proposition}[Idempotent semiring axioms]
The structure $(\TInt, \oplusT, \otimesT, \tInf, 0)$ satisfies:
\begin{enumerate}
  \item $(\TInt, \oplusT, \tInf)$ is a commutative idempotent monoid: $a \oplusT b = b \oplusT a$, $(a \oplusT b) \oplusT c = a \oplusT (b \oplusT c)$, $a \oplusT a = a$, and $\tInf \oplusT a = a = a \oplusT \tInf$.
  \item $(\TInt, \otimesT, 0)$ is a commutative monoid with absorbing element $\tInf$: $a \otimesT b = b \otimesT a$, $(a \otimesT b) \otimesT c = a \otimesT (b \otimesT c)$, $0 \otimesT a = a = a \otimesT 0$, and $\tInf \otimesT a = \tInf = a \otimesT \tInf$.
  \item $\otimesT$ distributes over $\oplusT$: $a \otimesT (b \oplusT c) = (a \otimesT b) \oplusT (a \otimesT c)$ and $(a \oplusT b) \otimesT c = (a \otimesT c) \oplusT (b \otimesT c)$.
  \item The natural order satisfies $a \le b \iff a \oplusT b = a$, is a total order with top $\tInf$, and both $\oplusT$ and $\otimesT$ are monotone in both arguments.
\end{enumerate}
\end{proposition}

To keep all finite-sum proofs elementary and free of \texttt{Finset} machinery, we define $\mathrm{finMin}_n : (\mathrm{Fin}\,n \to \TInt) \to \TInt$ by recursion on $n$:
\[
  \mathrm{finMin}_0(f) = \tInf, \qquad
  \mathrm{finMin}_{n+1}(f) = f(0) \oplusT \mathrm{finMin}_n(i \mapsto f(i+1)).
\]
By induction on $n$, $\mathrm{finMin}$ satisfies the universal property $c \le \mathrm{finMin}(f) \iff \forall i,\, c \le f(i)$, attains its value ($\mathrm{finMin}(f) = \tInf$ or $\exists i,\, \mathrm{finMin}(f) = f(i)$), distributes over $\otimesT$ and $\oplusT$, and commutes with nested $\mathrm{finMin}$ (\texttt{finMin\_comm}).

\section{Tropical Square Matrices and Semiring Structure}

For $n \in \mathbb{N}$, let $\TMat$ be the type of functions $\mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \TInt$. Define:
\begin{itemize}
  \item the zero matrix $T_{ij} = \tInf$ (\texttt{tMatTop}),
  \item the identity matrix $I_{ij} = 0$ if $i = j$ and $\tInf$ otherwise (\texttt{tId}),
  \item entrywise tropical sum $(A \oplusT B)_{ij} = A_{ij} \oplusT B_{ij}$ (\texttt{tMatMin}),
  \item tropical product $(A \otimesT B)_{ij} = \mathrm{finMin}_k(A_{ik} \otimesT B_{kj})$ (\texttt{tMul}),
  \item entrywise order $A \le B \iff \forall i,j,\, A_{ij} \le B_{ij}$ (\texttt{tMatLe}),
  \item powers $A^0 = I$, $A^{k+1} = A \otimesT A^k$ (\texttt{tPow}),
  \item partial sums $S_0(A) = I$, $S_{m+1}(A) = S_m(A) \oplusT A^{m+1}$ (\texttt{tPartialSum}),
  \item truncated Kleene star $A^* = S_{n-1}(A)$ (\texttt{kleeneStar}).
\end{itemize}

\begin{theorem}[Matrix semiring axioms]
For every $n \in \mathbb{N}$ and all $A, B, C \in \TMat$:
\begin{enumerate}
  \item $(A \otimesT B) \otimesT C = A \otimesT (B \otimesT C)$ (\texttt{tMul\_assoc}),
  \item $I \otimesT A = A = A \otimesT I$ (\texttt{tMul\_id\_left}, \texttt{tMul\_id\_right}),
  \item $T \otimesT A = T = A \otimesT T$ (\texttt{tMul\_top\_left}, \texttt{tMul\_top\_right}),
  \item $A \otimesT (B \oplusT C) = (A \otimesT B) \oplusT (A \otimesT C)$ and $(A \oplusT B) \otimesT C = (A \otimesT C) \oplusT (B \otimesT C)$,
  \item $A^{p+q} = A^p \otimesT A^q$ (\texttt{tPow\_add}), and $A^{k+1} = A \otimesT A^k = A^k \otimesT A$,
  \item $S_{m+1}(A) = I \oplusT (A \otimesT S_m(A))$ (\texttt{tPartialSum\_succ\_factor}).
\end{enumerate}
\end{theorem}

The proof of \texttt{tMul\_assoc} follows directly from \texttt{tAdd\_finMin\_right}, \texttt{finMin\_comm}, \texttt{tAdd\_assoc}, and \texttt{tAdd\_finMin\_left}. The factorization \texttt{tPartialSum\_succ\_factor} is a four-line induction using \texttt{tMul\_tMatMin\_distrib\_left} and associativity of $\oplusT$.

\section{Exact Walk-Weight Characterization}

We formalize a directed walk of length $k$ from $i$ to $j$ in $\mathrm{Fin}\,n$ as an inductive family $\mathrm{Walk}\,n\,k\,i\,j$:
\begin{itemize}
  \item $\mathrm{nil}(i) : \mathrm{Walk}\,n\,0\,i\,i$ with weight $0$ and vertex list $[i]$,
  \item $\mathrm{cons}(i, w) : \mathrm{Walk}\,n\,(k+1)\,i\,j$ for $w : \mathrm{Walk}\,n\,k\,m\,j$, with weight $A_{im} \otimesT \mathrm{weight}_A(w)$ and vertex list $i :: \mathrm{vertices}(w)$.
\end{itemize}

\begin{theorem}[Exact walk-weight characterization (\texttt{tPow\_exact\_walk\_weight})]
For any $A \in \TMat$, $k \in \mathbb{N}$, and $i, j \in \mathrm{Fin}\,n$:
\begin{enumerate}
  \item For every walk $w : \mathrm{Walk}\,n\,k\,i\,j$, $(A^k)_{ij} \le \mathrm{weight}_A(w)$.
  \item If $(A^k)_{ij} \neq \tInf$, then there exists a walk $w : \mathrm{Walk}\,n\,k\,i\,j$ such that $\mathrm{weight}_A(w) = (A^k)_{ij}$.
  \item If $(A^k)_{ij} = \tInf$, then every walk $w : \mathrm{Walk}\,n\,k\,i\,j$ has $\mathrm{weight}_A(w) = \tInf$.
\end{enumerate}
\end{theorem}

Part~(2) carefully handles the case $k = 0$, $i \neq j$ where no walk exists and $(A^0)_{ij} = I_{ij} = \tInf$; for all finite entries, attainment is proved by induction on $k$ using \texttt{exists\_finMin\_eq}.

\section{Cycle Extraction and Exact Kleene Star Stabilization}

Every walk $w : \mathrm{Walk}\,n\,k\,i\,j$ visits $k + 1$ vertices (\texttt{vertices\_length}). We prove the pigeonhole principle on lists directly by induction on $n$:

\begin{lemma}[Pigeonhole principle (\texttt{not\_nodup\_of\_length\_gt})]
If $\ell$ is a list over $\mathrm{Fin}\,n$ with $|\ell| > n$, then $\ell$ is not duplicate-free ($\neg\,\ell.\mathrm{Nodup}$).
\end{lemma}

\begin{proof}
The base case $n = 0$ is immediate because $\mathrm{Fin}\,0$ is empty. For $n + 1$, define $f : \mathrm{Fin}\,(n+1) \to \mathrm{Option}\,(\mathrm{Fin}\,n)$ mapping $0 \mapsto \mathrm{none}$ and $x > 0 \mapsto \mathrm{some}(x - 1)$. If $\ell$ is duplicate-free, then $\ell' = \ell.\mathrm{filterMap}\,f$ is duplicate-free over $\mathrm{Fin}\,n$ and satisfies $|\ell| \le |\ell'| + 1$, so $|\ell'| > n$, contradicting the induction hypothesis.
\end{proof}

Combining this with walk splitting at any member vertex (\texttt{walk\_split\_at\_mem}) gives:

\begin{lemma}[Cycle extraction (\texttt{walk\_extract\_cycle\_of\_ge})]
If $w : \mathrm{Walk}\,n\,k\,i\,j$ has length $k \ge n$, then there exist a vertex $v \in \mathrm{Fin}\,n$, lengths $r \ge 1$ and $k'$ with $k' + r = k$, a non-empty cycle $c : \mathrm{Walk}\,n\,r\,v\,v$, and a strictly shorter walk $w' : \mathrm{Walk}\,n\,k'\,i\,j$ such that
\[
  \mathrm{weight}_A(w) \;=\; \mathrm{weight}_A(c) \otimesT \mathrm{weight}_A(w').
\]
\end{lemma}

Say $A$ has \emph{no negative-weight cycles} (\texttt{hasNoNegativeCycles}) if $0 \le (A^k)_{ii}$ for all $i \in \mathrm{Fin}\,n$ and all $k \ge 1$. Repeatedly applying cycle extraction via strong induction on $k$ yields:

\begin{lemma}[Walk shortening (\texttt{walk\_shorten\_lt\_n})]
If $A$ has no negative-weight cycles, then for every walk $w : \mathrm{Walk}\,n\,k\,i\,j$ there exist $k' < n$ and a walk $w' : \mathrm{Walk}\,n\,k'\,i\,j$ with $\mathrm{weight}_A(w') \le \mathrm{weight}_A(w)$.
\end{lemma}

\begin{theorem}[Exact Kleene Star Stabilization (\texttt{tPartialSum\_stabilizes})]
If $A \in \TMat$ has no negative-weight cycles, then:
\begin{enumerate}
  \item $A^* \le A^k$ entrywise for all $k \ge 0$ (\texttt{kleeneStar\_le\_tPow}), and
  \item $S_m(A) = A^*$ for every $m \ge n - 1$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Fixed-point identities and idempotence]
If $A \in \TMat$ has no negative-weight cycles, then:
\begin{align*}
  I \oplusT (A \otimesT A^*) &= A^* && (\texttt{kleeneStar\_fixed\_left}), \\
  I \oplusT (A^* \otimesT A) &= A^* && (\texttt{kleeneStar\_fixed\_right}), \\
  A^* \otimesT A^* &= A^* && (\texttt{kleeneStar\_idem}).
\end{align*}
\end{theorem}

The left fixed-point identity is an immediate corollary of \texttt{tPartialSum\_succ\_factor} and stabilization at $m = n$. The right fixed-point identity and idempotence follow directly from \texttt{kleeneStar\_le\_tPow}, \texttt{tPow\_add}, and \texttt{exists\_tPow\_eq\_tPartialSum}.

\section{Exact Negative-Cycle Detection (Bellman--Ford)}

Define \texttt{hasNegativeCycle}~$A$ to mean $\exists i \in \mathrm{Fin}\,n,\,\exists k \ge 1,\, (A^k)_{ii} < 0$. Clearly \texttt{hasNoNegativeCycles}~$A \iff \neg\,\texttt{hasNegativeCycle}$~$A$.

\begin{lemma}[Strict closed-walk splitting (\texttt{closed\_walk\_split\_strict})]
If $w : \mathrm{Walk}\,n\,k\,i\,i$ is a closed walk of length $k > n$, then removing a cycle from the tail of $w$ yields a non-empty cycle $c : \mathrm{Walk}\,n\,r\,v\,v$ and a non-empty closed walk $w' : \mathrm{Walk}\,n\,k'\,i\,i$ with $1 \le r < k$, $1 \le k' < k$, and $\mathrm{weight}_A(w) = \mathrm{weight}_A(c) \otimesT \mathrm{weight}_A(w')$.
\end{lemma}

If $\mathrm{weight}_A(c) \otimesT \mathrm{weight}_A(w') < 0$, then at least one of $\mathrm{weight}_A(c) < 0$ or $\mathrm{weight}_A(w') < 0$ holds (\texttt{tAdd\_lt\_zero\_cases}). Strong induction on $k$ yields both main detection theorems:

\begin{theorem}[Bellman--Ford Negative-Cycle Detection (\texttt{hasNegativeCycle\_iff\_bounded})]
For any $A \in \TMat$,
\[
  \mathrm{hasNegativeCycle}(A) \iff \exists i \in \mathrm{Fin}\,n,\;\exists k \in \mathbb{N},\; 1 \le k \le n \;\land\; (A^k)_{ii} < 0.
\]
\end{theorem}

\begin{corollary}[Diagonal criterion (\texttt{hasNoNegativeCycles\_iff\_diag\_zero})]
For any $A \in \TMat$,
\[
  \mathrm{hasNoNegativeCycles}(A) \iff \forall i \in \mathrm{Fin}\,n,\; S_n(A)_{ii} = 0.
\]
\end{corollary}

\section{Worked Examples}

Both worked examples below are defined in \texttt{Paper24.lean} and verified both via \texttt{\#eval} and as machine-checked theorems via \texttt{rfl} and \texttt{decide}.

\begin{example}[Sharp stabilization at $m = n - 1 = 3$]
Consider the $4 \times 4$ matrix \texttt{exGraph4} representing a directed graph with a zero-weight Hamiltonian cycle $0 \xrightarrow{2} 1 \xrightarrow{3} 2 \xrightarrow{1} 3 \xrightarrow{-6} 0$ and shortcut edge $0 \xrightarrow{10} 2$:
\[
  A = \begin{pmatrix}
    \tInf & 2 & 10 & \tInf \\
    \tInf & \tInf & 3 & \tInf \\
    \tInf & \tInf & \tInf & 1 \\
    -6 & \tInf & \tInf & \tInf
  \end{pmatrix}.
\]
Evaluating $S_m(A)$ in Lean~4 yields:
\begin{align*}
  S_2(A) &= \begin{pmatrix}
    0 & 2 & 5 & 11 \\
    \tInf & 0 & 3 & 4 \\
    -5 & \tInf & 0 & 1 \\
    -6 & -4 & 4 & 0
  \end{pmatrix}, &
  S_3(A) = S_4(A) &= \begin{pmatrix}
    0 & 2 & 5 & 6 \\
    -2 & 0 & 3 & 4 \\
    -5 & -3 & 0 & 1 \\
    -6 & -4 & -1 & 0
  \end{pmatrix}.
\end{align*}
Thus $S_2(A)_{0,3} = 11 > 6 = S_3(A)_{0,3}$, showing that $m = n - 1 = 3$ is sharp. Because $S_4(A)_{ii} = 0$ for all $i \in \mathrm{Fin}\,4$ (\texttt{exGraph4\_diag\_zero}), the diagonal criterion immediately certifies \texttt{exGraph4\_no\_neg\_cycles}, \texttt{exGraph4\_stabilizes\_4} ($S_4(A) = A^*$), and \texttt{exGraph4\_idem} ($A^* \otimesT A^* = A^*$).
\end{example}

\begin{example}[Negative cycle of length $n = 4$ detected precisely at $S_4$]
Changing the edge $3 \to 0$ from $-6$ to $-7$ yields \texttt{exNegCycle4}, whose unique cycle has total weight $2 + 3 + 1 - 7 = -1$. Evaluating in Lean~4 gives:
\begin{align*}
  S_3(B) &= \begin{pmatrix}
    0 & 2 & 5 & 6 \\
    -3 & 0 & 3 & 4 \\
    -6 & -4 & 0 & 1 \\
    -7 & -5 & -2 & 0
  \end{pmatrix}, &
  S_4(B) &= \begin{pmatrix}
    -1 & 2 & 5 & 6 \\
    -3 & -1 & 3 & 4 \\
    -6 & -4 & -1 & 1 \\
    -7 & -5 & -2 & -1
  \end{pmatrix}.
\end{align*}
All diagonal entries of $S_3(B)$ are still $0$ (\texttt{exNegCycle4\_S3\_diag\_zero}), while $S_4(B)_{0,0} = -1 < 0$ (\texttt{exNegCycle4\_S4\_diag\_0}), certifying \texttt{exNegCycle4\_has\_neg\_cycle} and demonstrating that the Bellman--Ford threshold $k \le n$ is sharp.
\end{example}

\section{Formal Verification Summary}

All definitions and theorems are contained in \texttt{HexagonPapers/Paper24.lean} (also packaged standalone in \texttt{anc/Paper24.lean}) and compile cleanly under \texttt{leanprover/lean4:v4.37.1} with zero errors, zero warnings, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:verification} summarizes the key machine-checked results and their exact axiom dependencies reported by \texttt{\#print axioms}.

\begin{table}[htbp]
\centering
\caption{Summary of formally verified theorems in \texttt{HexagonPapers.Paper24}.}
\label{tab:verification}
\small
\begin{tabular}{@{}lp{5.8cm}l@{}}
\toprule
Lean Theorem & Statement & Axioms \\
\midrule
\texttt{TInt.tAdd\_tMin\_distrib\_left} & $a \otimesT (b \oplusT c) = (a \otimesT b) \oplusT (a \otimesT c)$ & std.\ only \\
\texttt{tMul\_assoc} & $(A \otimesT B) \otimesT C = A \otimesT (B \otimesT C)$ & std.\ only \\
\texttt{tMul\_tMatMin\_distrib\_left} & $A \otimesT (B \oplusT C) = (A \otimesT B) \oplusT (A \otimesT C)$ & std.\ only \\
\texttt{tPow\_exact\_walk\_weight} & Exact min walk-weight characterization of $(A^k)_{ij}$ & std.\ only \\
\texttt{not\_nodup\_of\_length\_gt} & Pigeonhole principle for lists over $\mathrm{Fin}\,n$ & std.\ only \\
\texttt{walk\_extract\_cycle\_of\_ge} & Cycle extraction for walks of length $k \ge n$ & std.\ only \\
\texttt{walk\_shorten\_lt\_n} & Walk shortening to length $< n$ (no neg.\ cycles) & std.\ only \\
\texttt{kleeneStar\_le\_tPow} & $A^* \le A^k$ entrywise for all $k \ge 0$ & std.\ only \\
\texttt{tPartialSum\_stabilizes} & $S_m(A) = A^*$ for all $m \ge n - 1$ & std.\ only \\
\texttt{kleeneStar\_fixed\_left} & $I \oplusT (A \otimesT A^*) = A^*$ & std.\ only \\
\texttt{kleeneStar\_fixed\_right} & $I \oplusT (A^* \otimesT A) = A^*$ & std.\ only \\
\texttt{kleeneStar\_idem} & $A^* \otimesT A^* = A^*$ & std.\ only \\
\texttt{hasNegativeCycle\_iff\_bounded} & Neg.\ cycle $\iff \exists i,\, 1 \le k \le n,\, (A^k)_{ii} < 0$ & std.\ only \\
\texttt{hasNoNegativeCycles\_iff\_diag\_zero} & No neg.\ cycles $\iff \forall i,\, S_n(A)_{ii} = 0$ & std.\ only \\
\bottomrule
\end{tabular}
\end{table}

\noindent Here ``std.\ only'' denotes the exact standard Lean~4 axiom set \texttt{[propext, Classical.choice, Quot.sound]}.

\end{document}